\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}

\setlist{leftmargin=2em,itemsep=2pt,topsep=4pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\calO}{\mathcal O}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\SL}{SL}

\begin{document}

\title{Explicit lattice packings}

\author{}
\date{November 2026}

\begin{abstract}
We give explicit lattices in large dimension $n$ with packing density at
least $2^{-1.2463n}$. The best previous explicit lattices reached
$2^{-1.3889n}$. A simpler version of the construction reaches
$2^{-1.3n}$, and a basis can be computed in time polynomial in $n$. We
build the lattices from the Leech lattice, a Ramanujan graph and
algebraic-geometry codes. We also explain what would be needed to push
the same construction past the Minkowski--Hlawka bound $2^{-n}$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Dense lattices in high dimensions}

Let $\Lambda\subset\R^n$ be a lattice of rank $n$. Its Hermite invariant
$\gamma(\Lambda)=\lambda_1(\Lambda)^2/\covol(\Lambda)^{2/n}$ is the squared
length of a shortest nonzero vector after rescaling $\Lambda$ to covolume
one, and the density of the associated packing of equal balls is
$\Delta(\Lambda)=V_n\gamma(\Lambda)^{n/2}2^{-n}$, where $V_n$ is the volume
of the unit ball. A sequence with $\gamma(\Lambda_n)\ge(c-o(1))n$ has
density at least $2^{-(E(c)+o(1))n}$, where
$E(c)=1-\tfrac12\log_2(2\pi ec)$; see Section~\ref{sec:prelim}.

The Minkowski--Hlawka theorem \cite{hlawka} asserts that lattices with
$\Delta(\Lambda)\ge\zeta(n)2^{1-n}$ exist in every dimension. In the
normalization above this corresponds to $c=1/(2\pi e)=0.05855\ldots$ and
$E=1$. The existential bound has been improved by polynomial factors, by
Rogers \cite{rogers}, Ball \cite{ball}, Vance \cite{vance}, Venkatesh
\cite{venkatesh} and Klartag \cite{klartag}, who obtains lattices of
density at least $cn^22^{-n}$. Abuya, Gargava and Zhao \cite{agz} combined
Klartag's method with Venkatesh's cyclotomic symmetries and gained a
further factor $\log\log n$ along a sparse sequence of dimensions. Gargava,
Gr\"obner and Simkin \cite{ggs} then obtained lattices of density
$\gg n^2\log\log n\,2^{-n}$ in every sufficiently large dimension. For
general packings Campos,
Jenssen, Michelen and Sahasrabudhe \cite{cjms} obtained density
$(1-o(1))\tfrac12 n\log n\,2^{-n}$. On the other side, the
Kabatiansky--Levenshtein bound \cite{kabatiansky-levenshtein} gives
$\Delta\le2^{-(0.599\ldots+o(1))n}$ for every packing. All of the lower bounds
above are existential: they show that a random lattice, or a random element
of a structured family, is good with positive probability.

\subsection{Explicit constructions}

Finding an explicit sequence of lattices with $E(c)$ bounded, let alone
$E(c)\le1$, is a much harder problem.

\emph{What we mean by explicit.} The word is used in different ways in the
literature, so we state our meaning plainly. A sequence of lattices
$\Lambda_n$ is \emph{explicit} if there is a deterministic algorithm that,
given $n$, outputs a basis of $\Lambda_n$ in time polynomial in $n$. The
bound on the minimum must then be proved for the lattice that the algorithm
outputs. The algorithm does not have to check the bound itself.

This is the analogue of the notion used for error-correcting codes, where
one asks for codes that can be written down in polynomial time. There,
random codes meet the Gilbert--Varshamov bound, but no polynomial-time
construction of binary codes on that bound is known. Dense lattices are in
the same position.

The definition rules out several familiar ways of producing good lattices.
\begin{itemize}
\item \emph{Random lattices.} The Minkowski--Hlawka theorem and all its
 improvements show that a random lattice from a suitable distribution is good
 with positive probability. This does not give a specific lattice.
\item \emph{Randomized algorithms.} An algorithm that flips coins and
 succeeds with high probability is not allowed, even if it runs fast. Its
 output is a distribution, not a sequence.
\item \emph{Exhaustive search.} One can list exponentially many candidates
 and keep a good one. The effective versions of the Minkowski--Hlawka theorem
 do this, in time $\exp(O(n\log n))$. This is deterministic, but it is not
 polynomial time.
\item \emph{Testing candidates by their minimum.} Computing the minimum of a
 lattice is the shortest vector problem, which is NP-hard under randomized
 reductions. So even a short list of candidates cannot be tested in
 polynomial time by computing minima.
\item \emph{Existence without construction.} A construction that uses an
 object known only to exist, such as a code on the Gilbert--Varshamov bound,
 is not explicit unless that object can itself be produced in polynomial
 time.
\end{itemize}

The definition also allows some things that deserve to be said openly. Any
fixed finite object may be used, however it was found, because it costs
constant time. Our constructions use the Leech lattice and several large
fixed integers in this way. Constants may be enormous: in our constructions
the graph degree is $2^{36}+1$ or $2^{120}+1$, and the smallest lattices are
far too large to write down in practice. The definition is a statement about
growth rates, not about practical computation. Finally, a search over
polynomially many candidates would be allowed, but our constructions do not
use any search.

Lattices given by a canonical algebraic definition, such as the lattices
built from class field towers below, are explicit in a weaker sense. They
are described exactly, but a polynomial-time algorithm for a basis may not
be known. We point this out where it matters.

\emph{Construction complexity.} The systematic study of how hard it is to
construct dense packings goes back to Litsyn and Tsfasman
\cite{litsyn-tsfasman}. They proposed to measure a family of packings by
the complexity of a deterministic procedure that describes it, and they
showed that packings of Minkowski--Hlawka quality, with density
$2^{-(1+o(1))n}$, can be described with complexity $\exp(O(n\log n))$; a
graph-theoretic proof of this, together with a gain of a linear factor, was
later given by Krivelevich, Litsyn and Vardy \cite{klv}. Litsyn and
Tsfasman also gave constructive families of packings with density exponent
$1.31$ and of lattices with exponent $2.30$. The known constructive bounds,
separated according to whether the construction complexity is polynomial or
exponential in the dimension, are collected in the book of Tsfasman and
Vl\u{a}du\c{t} \cite[p.~628]{tsfasman-vladut}. The effective versions of
the Minkowski--Hlawka theorem due to Rush \cite{rush}, Gaborit and Z\'emor
\cite{gaborit-zemor}, Moustrou \cite{moustrou} and Gargava and Serban
\cite{gargava-serban} search a structured family of lattices in time
$\exp(O(n\log n))$. As Gargava and Serban put it, ``currently known
polynomial time algorithms produce lattices whose densities are
exponentially worse than these bounds'' \cite{gargava-serban}.

\emph{Classical explicit lattices.} The Barnes--Wall, Craig and
Mordell--Weil lattices \cite[Chapters~1 and~8]{splag} are records in many
fixed dimensions, but their densities have the form $2^{-n\cdot\omega(1)}$,
that is, $E(c)\to\infty$. Root lattices are also asymptotically bad.
Multilevel constructions from polynomial-time codes, such as those of Mook
and Peikert \cite{mook-peikert}, achieve $\lambda_1^2$ of order $n/\log n$,
which again gives $c\to0$.

\emph{Global fields.} Asymptotically good lattices with explicit algebraic
descriptions come from global fields, and most of what is known is due to
Tsfasman and his coauthors. Tsfasman's survey \cite{tsfasman-asterisque}
describes eight constructions of codes and lattices from number fields and
function fields, using either their additive or their multiplicative
structure. He stresses that ``it is in fact very difficult to construct
asymptotically good lattices explicitly [\ldots], and each construction
leading to good lattices is of interest''. In the additive construction, the ring of
integers of a number field in an infinite unramified class field tower is
embedded in Euclidean space. Martinet's tower \cite{martinet-tower} gives
exponent $2.2218\ldots$, and the Odlyzko--Serre discriminant bounds show
that this construction can never do better than $1.193\ldots$ (or
$1.694\ldots$ under the generalized Riemann hypothesis). Rosenbloom and
Tsfasman \cite{rosenbloom-tsfasman} introduced multiplicative lattices: the
lattice of logarithmic embeddings of units, or of divisors of $S$-units, in
a global field. Their function field version was found independently by
Quebbemann (see \cite{tsfasman-asterisque}). The best of these are the
congruence sublattices of the function field lattices. On a
Garcia--Stichtenoth tower over $\F_{47^2}$ they give
\begin{equation}\label{eq:rt}
 \gamma(\Lambda_n)\ge(0.0341511\ldots-o(1))\,n,\qquad
 \Delta(\Lambda_n)\ge2^{-(1.3888\ldots+o(1))n}
\end{equation}
\cite[Theorem~6.2]{tsfasman-asterisque}. To our knowledge \eqref{eq:rt} has
been the best bound for a sequence of lattices with an explicit algebraic
description. These lattices are canonical: for each curve in the tower the
lattice is the group of divisors of the functions that are congruent to
$1$ modulo a fixed power of one place and whose divisors are supported on a
fixed set of rational points. Their minimum is
easy to bound, and their covolume is controlled by class numbers. Computing
a basis, however, amounts to computing all relations among the classes of
the chosen points in the divisor class group of a curve of genus
proportional to $n$, and we do not know a polynomial-time algorithm for
that.

\emph{Class field towers and unit distances.} Class field towers recently
played a central role in another problem of discrete geometry. Erd\H{o}s
conjectured that $n$ points in the plane determine at most $n^{1+o(1)}$
pairs at distance one. This conjecture was disproved in 2026. The first
construction was found by an internal model at OpenAI, and Sawin
\cite{sawin-unit} then gave sets with more than $n^{1.014}$ unit distances;
see Alon, Bloom, Gowers, Litt, Sawin, Shankar, Tsimerman, Wang and Wood
\cite{unit-distance} for an account. The construction uses CM fields in an
infinite Golod--Shafarevich class field tower. In such a tower the degree
grows while the root discriminant stays bounded. Through the Minkowski
embedding, the ring of integers then stays a well-shaped lattice, much as in
the lattice constructions above. Many of its elements have absolute value
$1$ in every complex embedding, and looking at one complex coordinate turns
pairs of lattice points into pairs of points at distance one. Alon et
al.\ point out that these are the same towers that Litsyn and Tsfasman used
for lattice packings. In both problems, a bounded root discriminant is what
makes the geometry work.

\emph{Packings that are not lattices.} Concatenating the Rosenbloom--Tsfasman
lattices with codes, Xing \cite{xing} and Cheng \cite{cheng} obtained
density exponent $1.2653$. Their packings are not shown to be lattices, and
they use codes on the Gilbert--Varshamov bound, for which only exponential
time or randomized constructions are known.

In this language, Theorem~\ref{thm:A} below is a polynomial-time
construction of lattices with density exponent $1.30\ldots$, below the
exponents of Litsyn--Tsfasman and Rosenbloom--Tsfasman. Theorem~\ref{thm:B}
is given by the same kind of explicit algebraic data. Its exponent,
$1.2462\ldots$, is smaller than every exponent quoted above, whether for
lattices or not. Both remain well above the exponent $1$ of the
Minkowski--Hlawka bound.

\subsection{Results}

\begin{maintheorem}\label{thm:A}
There is an explicit sequence of lattices $\Lambda_u$, $u\ge2$, of ranks
$n_u\to\infty$, such that
\[
 \frac{\gamma(\Lambda_u)}{n_u}\ >\ \frac1{26}\quad\text{for every }u\ge2,
 \qquad\text{and}\qquad
 \liminf_{u\to\infty}\frac{\gamma(\Lambda_u)}{n_u}\ \ge\ 0.038635588\ldots .
\]
A basis of $\Lambda_u$ can be computed by a deterministic algorithm in time
polynomial in $n_u$.
\end{maintheorem}

\begin{maintheorem}\label{thm:B}
There is a sequence of lattices $\Lambda_t$, $t\ge2^{20}$, given by explicit
algebraic data, of ranks $n_t\to\infty$, such that
\[
 \liminf_{t\to\infty}\frac{\gamma(\Lambda_t)}{n_t}\ \ge\
 0.0416175026437\ldots,
 \qquad
 \Delta(\Lambda_t)\ \ge\ 2^{-(1.246238+o(1))\,n_t}.
\]
\end{maintheorem}

Theorem~\ref{thm:A} improves \eqref{eq:rt} by $13\%$ in the coefficient
and Theorem~\ref{thm:B} by $22\%$; the density exponents are
$E=1.30\ldots$ and $E=1.2462\ldots$. In terms of the Minkowski--Hlawka
coefficient, the two theorems reach $66\%$ and $71\%$ of $1/(2\pi e)$.

Theorem~\ref{thm:A} is explicit in the sense defined above, and we prove
this in Section~\ref{sec:basis}. The lattices of Theorem~\ref{thm:B} are
built from fixed data by the same kinds of steps, and we explain at the end
of Section~\ref{sec:partII} why the same basis algorithm applies. We have
not written out that argument in full detail, so we state
Theorem~\ref{thm:B} without the word ``explicit''.

The first theorem is included because its proof is short and contains all
the ideas: one prime of $\Z[i]$, two nested families of codes, and one graph.
The second theorem refines the same argument and is the main quantitative
result. Both are completely uniform: the parameters are fixed numbers, and
the dimension grows through the size of a Ramanujan graph and the height in
a tower of function fields. The ranks are astronomically large, since the
graph degree is $2^{36}+1$ in Theorem~\ref{thm:A} and $2^{120}+1$ in
Theorem~\ref{thm:B}; the results are asymptotic.

\subsection{The construction}

The lattices are sublattices of $B^M$, where $B$ is the Leech lattice and
$M$ is the number of edges of a Ramanujan graph. We use two kinds of
conditions on $x=(x_e)\in B^M$.

\emph{Graph equations.} At each vertex of a $d$-regular bipartite Ramanujan
graph \cite{morgenstern} we impose a fixed number $h$ of integer linear
equations on the vectors attached to the incident edges, with Vandermonde
coefficients. A nonzero solution must then be nonzero on at least $h+1$
edges at every vertex it touches, and the expander mixing lemma shows
that it is nonzero on a fixed positive proportion $\sigma$ of all edges
(Lemma~\ref{lem:graph}). Since $h/d$ is tiny, these equations cost almost
nothing in covolume. The resulting lattice $L$ has minimum of order
$\sigma M$, which is far too small by itself, but which grows linearly in
$M$.

\emph{Multilevel congruences.} The Leech lattice is a module over the
Lipschitz quaternions, so it carries similarities $\alpha$ of squared scale
$q$ for $q=2,3,5,7,11,13,23$, and the residue groups $B/\alpha B$ are
vector spaces of dimension $12$ over $\F_q$. We identify $(B/\alpha B)^M$
with $\F_{q^{12}}^M$ and impose, digit by digit in the $\alpha$-adic
expansion, that the residues lie in nested algebraic-geometry codes from
the Garcia--Stichtenoth tower. This is a multilevel version of
Construction~D \cite[Chapter~8]{splag} over a quadratic order. If the first
nonzero digit of a vector occurs at level $j$, the code at that level forces
many nonzero components, each of squared length at least $4$; the designed
distances decrease like $q^{-j}$, matching the growth of the squared scale,
so every level gives the same lower bound $4\delta M$. Riemann--Roch bounds
the index, and the near-optimal genus of the tower keeps the cost small.

A vector divisible by all the similarities is handled by the graph: after
dividing out a fixed similarity of squared scale $D$, it lies in $L$, and
$D\sigma M$ exceeds $\delta M$ once $D$ is a large enough constant. The
graph therefore replaces an unbounded number of code levels by a bounded
number, and its cost vanishes in the limit.

For Theorem~\ref{thm:B} we use congruences at several primes. Their
similarities do not commute, and a code imposed at one prime is not
preserved by the similarities used at another. We resolve this by
transporting each code through the product of the preceding similarities,
which is invertible modulo the relevant prime power
(Lemma~\ref{lem:transport}). The order of the primes and the number of
levels at each are chosen by optimizing an explicit formula, \eqref{eq:cB};
no lattice is examined in the process.

\subsection{Limits of the method and a route to the Minkowski--Hlawka bound}

The proofs charge exactly $4$, the minimum of the Leech lattice, to each
nonzero component at the first nonzero digit. In
Section~\ref{sec:limits} we show that no choice of primes, levels and
distances lets an argument of this kind certify more than
$1/(12e\log2)=0.0442\ldots$ (Proposition~\ref{prop:ceiling});
Theorem~\ref{thm:B} reaches $94\%$ of this ceiling.

The ceiling is a property of the proof, not of the lattices. Counting the
short vectors of $B^M$ suggests that the lattices of Theorem~\ref{thm:B}
have a considerably larger minimum than we can prove. More importantly, the
architecture separates the problem into a question about codes. If a
minimum argument could charge each nonzero component an average of
$4\varkappa$ instead of $4$, the ceiling would become $\varkappa/(12e\log 2)$,
which exceeds the Minkowski--Hlawka coefficient $1/(2\pi e)$ as soon as
\[
 \varkappa>\frac{6\log2}{\pi}=1.3238\ldots .
\]
The Leech lattice leaves room for this. Over each nonzero residue modulo a
similarity of squared scale $2$, only $24$ of the $4096$ possible next
digits give a vector of squared length $4$; all others give $6$ or $8$
(Proposition~\ref{prop:fibres}). A second digit that avoids these $24$
classes gives $\varkappa=3/2$. What is missing is a weighted distance bound
for explicit nested pairs of algebraic-geometry codes coupled by a fixed
linear map. Such a bound would give an explicit sequence of lattices
exceeding the Minkowski--Hlawka bound by an exponential factor in density.
We formulate this precisely in Section~\ref{sec:route}, and we point out why
it cannot hold for a typical choice of coupling: the required property must
come from algebraic structure, not from averaging. We regard this as a
concrete route toward explicit lattices beyond the Minkowski--Hlawka bound,
but we do not claim to have carried it out.

\subsection{Organization}

Section~\ref{sec:prelim} collects facts about lattices, the Leech lattice
and its quaternionic structure, the Garcia--Stichtenoth tower and
Ramanujan graphs. Section~\ref{sec:graph} constructs the graph lattice.
Section~\ref{sec:partI} proves Theorem~\ref{thm:A} and describes the basis
algorithm. Section~\ref{sec:partII} proves Theorem~\ref{thm:B}.
Section~\ref{sec:limits} proves the ceiling, computes the two-digit weights
of the Leech lattice, and discusses the route described above. The finite
identities used in the proofs (the action of $J$ and $K$ on the Leech
lattice, the similarity relations, and the rational inequalities) are
checked by short scripts described in Section~\ref{sec:verification}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Lattices and density}

A lattice $\Lambda\subset\R^N$ of rank $n$ is a discrete subgroup
isomorphic to $\Z^n$. Its covolume $\covol(\Lambda)$ is the
$n$-dimensional volume of a fundamental domain in the real span of
$\Lambda$, so that $\covol(\Lambda)^2$ is the Gram determinant of any
basis. We write
\[
 \lambda_1(\Lambda)^2=\min_{0\ne x\in\Lambda}\norm{x}^2,
 \qquad
 \gamma(\Lambda)=\frac{\lambda_1(\Lambda)^2}{\covol(\Lambda)^{2/n}}
\]
for the squared minimum and the Hermite invariant. The packing density
of the balls of radius $\lambda_1(\Lambda)/2$ centred at the points of
$\Lambda$ is
\begin{equation}\label{eq:density}
 \Delta(\Lambda)=\frac{V_n}{2^n}\,\gamma(\Lambda)^{n/2},
 \qquad V_n=\frac{\pi^{n/2}}{\Gamma(n/2+1)} .
\end{equation}
If $\gamma(\Lambda_n)\ge(c-o(1))n$ along a sequence of ranks
$n\to\infty$, Stirling's formula turns \eqref{eq:density} into
\begin{equation}\label{eq:exponent}
 \Delta(\Lambda_n)\ge2^{-(E(c)+o(1))n},
 \qquad
 E(c)=1-\tfrac12\log_2(2\pi e\,c).
\end{equation}
In particular $E(c)=1$ exactly when $c=1/(2\pi e)$, the coefficient of the
Minkowski--Hlawka theorem.

We use three elementary facts repeatedly.
\begin{enumerate}
\item If $\Lambda'\subseteq\Lambda$ has finite index, then
 $\covol(\Lambda')=[\Lambda:\Lambda']\,\covol(\Lambda)$.
\item If $\Lambda'\subseteq\Lambda$ and $\Lambda''\subseteq\Lambda$ have
 finite index, then
 $[\Lambda:\Lambda'\cap\Lambda'']\le[\Lambda:\Lambda'][\Lambda:\Lambda'']$,
 and $[L:L\cap\Lambda']\le[\Lambda:\Lambda']$ for every sublattice
 $L\subseteq\Lambda$ of full rank.
\item If $K\subseteq\Z^M$ is the integer kernel of an integer matrix of
 rank $M-r$, then $K$ is primitive, and $\covol(K)$ equals the covolume of
 the saturation of the row lattice. Hence, by Hadamard's inequality,
 $\covol(K)$ is at most the product of the Euclidean lengths of any
 $M-r$ linearly independent rows.
\end{enumerate}
The third fact is the classical duality between a primitive lattice and
its orthogonal complement in $\Z^M$; see for instance
\cite[Section~1.2]{martinet}.

\subsection{The Leech lattice and its quaternionic structure}\label{sec:leech}

Index coordinates of $\R^{24}$ by the projective line
$\Omega=\F_{23}\cup\{\infty\}$. Let $\mathcal G\subset\F_2^{\Omega}$ be the
extended quadratic residue code of length $24$, that is, the binary
span of the sets $\{\infty\}\cup(a+R)$, $a\in\F_{23}$, where $R$ is the set
of nonzero squares in $\F_{23}$. It is the extended binary Golay code,
a self-dual doubly even $[24,12,8]$ code \cite[Chapter~11]{splag}. We
use the standard model
\begin{equation}\label{eq:leech}
 B=\frac1{\sqrt8}\left\{a\in\Z^{\Omega}:
 \begin{array}{l}
 a_t\equiv m\pmod 2\text{ for all }t,\ \text{for some }m\in\{0,1\},\\[1pt]
 \bigl((a_t-m)/2\bmod 2\bigr)_{t\in\Omega}\in\mathcal G,
 \quad\sum_t a_t\equiv4m\pmod8
 \end{array}\right\}
\end{equation}
of the Leech lattice \cite[Chapter~4, Section~11]{splag}. It is the even
unimodular lattice of rank $24$ with no vectors of squared length $2$; it
has covolume $1$ and squared minimum $4$, and its theta series is
\begin{equation}\label{eq:leech-theta}
 \Theta_B(q)=\sum_{x\in B}q^{\norm{x}^2/2}
 =1+196560\,q^2+16773120\,q^3+398034000\,q^4+\cdots .
\end{equation}

\paragraph{Two anticommuting complex structures.}
The group $\SL_2(\F_{23})$ acts on $\Omega$ by fractional linear
transformations, and this action lifts to signed permutations of the
coordinates. Put $v_t=(t,1)$ for $t\in\F_{23}$ and $v_\infty=(1,0)$. For
$g\in\SL_2(\F_{23})$ write $gv_t=s_t\,v_{g(t)}$ with $s_t\in\F_{23}^\times$,
and let $\chi$ be the quadratic character of $\F_{23}^\times$. The signed
permutation matrix
\[
 \rho(g)e_t=\chi(s_t)\,e_{g(t)}
\]
preserves $B$; this is the classical monomial action of $\SL_2(\F_{23})$
on the Leech lattice \cite[Chapter~10]{splag}. Fix
\begin{equation}\label{eq:JK}
 J=\rho\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 K=\rho\begin{pmatrix}2&8\\8&-2\end{pmatrix}.
\end{equation}
Both matrices are orthogonal and map $B$ onto $B$, and
\begin{equation}\label{eq:quaternion-relations}
 J^2=K^2=-I,\qquad JK=-KJ .
\end{equation}
These are identities between explicit $24\times24$ signed permutation
matrices; they follow from multiplication in $\SL_2(\F_{23})$, using that
both matrices in \eqref{eq:JK} have order four and anticommute modulo
$\pm1$. The accompanying script checks them, together with
$J(B)=K(B)=B$, on a basis of $B$.

Thus $B$ is a module over the Lipschitz quaternions
$\Z\langle J,K\rangle$. For integers $a,b,c,d$ put
\[
 \alpha=aI+bJ+cK+dJK,\qquad \alpha^{*}=aI-bJ-cK-dJK .
\]
Because $J$, $K$ and $JK$ are orthogonal, skew-symmetric, square to $-I$
and anticommute in pairs, $\alpha^{*}$ is the transpose of $\alpha$ and
\begin{equation}\label{eq:similarity}
 \alpha^{*}\alpha=\alpha\alpha^{*}=q\,I,\qquad q=a^2+b^2+c^2+d^2 .
\end{equation}
So $\alpha$ is a similarity of squared scale $q$:
$\norm{\alpha x}^2=q\norm{x}^2$. It maps $B$ into $B$, and
$[B:\alpha B]=|\det\alpha|=q^{12}$. When $q=p$ is a prime, the relation
$p=\alpha\alpha^{*}$ gives $pB\subseteq\alpha B$, so $B/\alpha B$ is an
$\F_p$-vector space of dimension $12$. In this case $\alpha$ satisfies
$\alpha^2-2a\alpha+p=0$, the ring $\calO=\Z[\alpha]$ is an order in an
imaginary quadratic field, and $\calO/\alpha\calO\cong\F_p$.

We also use the scalar similarity $\alpha=pI$, for which $B/pB$ has
dimension $24$ over $\F_p$. In every case we identify the residue group
$B/\alpha B$ additively with a finite field $\F_{p^l}$ ($l=12$ or $24$) by a
fixed choice of basis. Only the additive structure of this identification
matters.

\subsection{Algebraic-geometry codes from the Garcia--Stichtenoth tower}\label{sec:tower}

Let $s$ be a prime power. The Garcia--Stichtenoth tower over $\F_{s^2}$
\cite{garcia-stichtenoth} is the sequence of function fields
\[
 F_1=\F_{s^2}(x_1),\qquad F_{k+1}=F_k(z_{k+1}),\qquad
 z_{k+1}^{s}+z_{k+1}=x_k^{s+1},\quad x_{k+1}=z_{k+1}/x_k .
\]
At height $k$, every place of $F_1$ corresponding to $x_1=a$ with
$a\in\F_{s^2}^{\times}$ splits completely in $F_k$, and the pole of $x_1$
is totally ramified. This gives a set of
\begin{equation}\label{eq:tower-count}
 N_s(k)=(s^2-1)s^{k-1}
\end{equation}
rational places, together with one further rational place $P_\infty$, and
the genus satisfies
\begin{equation}\label{eq:tower-genus}
 g_s(k)-1\le(s+1)s^{k-1}=\frac{N_s(k)}{s-1}
\end{equation}
\cite{garcia-stichtenoth}; see also \cite[Section~3.1]{ballet-rolland}
for these two statements in exactly this form.

Let $P_1,\ldots,P_M$ be distinct rational places different from
$P_\infty$, with $M\le N_s(k)$, and let $0\le D<M$. The one-point code
\[
 C=\ev\,\mathcal L(D P_\infty)
 =\bigl\{(f(P_1),\ldots,f(P_M)):\ f\in\mathcal L(DP_\infty)\bigr\}
 \subseteq\F_{s^2}^{M}
\]
has minimum Hamming distance at least $M-D$, because a nonzero function
with at most $D$ poles has at most $D$ zeros. By Riemann's inequality,
$\dim\mathcal L(DP_\infty)\ge D+1-g$, so $C$ has codimension at most
$M-D+g-1$ in $\F_{s^2}^M$. For $D\le D'$ these codes are nested. We
always list the split places in a fixed order (for instance
lexicographically in their coordinates), so that each code is
determined by $(s,k,M,D)$.

\subsection{Ramanujan graphs}\label{sec:ramanujan}

Let $Q$ be a power of $2$ and $k\ge2$ even. Morgenstern
\cite[Theorems~5.11--5.13]{morgenstern} gives an explicit set of $Q+1$
generators of $\PSL_2(\F_{Q^k})$ whose Cayley graph is $(Q+1)$-regular,
connected and non-bipartite, with all eigenvalues other than $Q+1$ of
absolute value at most $2\sqrt Q$. Its bipartite double cover is
$(Q+1)$-regular with $N=|\PSL_2(\F_{Q^k})|=Q^{3k}-Q^k$ vertices on each
side, and its eigenvalues are $\pm$ those of the Cayley graph. We call a
bipartite $d$-regular graph with $N$ vertices on each side
\emph{$\lambda$-expanding} if all its eigenvalues other than $\pm d$ have
absolute value at most $\lambda$. The double cover above is
$2\sqrt Q$-expanding.

\section{Lattices from graph kernels}\label{sec:graph}

Both constructions start from the same lattice. Its purpose is to handle
vectors that are divisible by a very large similarity, so that only a
bounded number of congruence levels is needed. It costs almost nothing
in covolume.

\subsection{Moment equations at the vertices}

Let $G$ be a bipartite $d$-regular graph with $N$ vertices on each side
and $m_G=dN$ edges. Let $1\le h<d$ and let $P\ge d$ be a prime. At each
vertex $v$ label the $d$ incident edges by distinct integers
$a_v(e)\in\{0,1,\ldots,d-1\}$. For an integer $k$ let $[k]_P$ denote its
representative in $(-P/2,P/2]$. The \emph{moment equations} of $G$ are
\begin{equation}\label{eq:moment}
 \sum_{e\ni v}\,[a_v(e)^j]_P\;x_e=0
 \qquad(v\in V(G),\ 0\le j<h),
\end{equation}
with the convention $a^0=1$, so that the equation with $j=0$ says that the
values on the edges at $v$ sum to zero. Let $E'\subseteq E(G)$ be a set of
$M$ edges, and let $K\subseteq\Z^{E'}$ be the group of integer vectors on
$E'$ which, extended by zero to $E(G)$, satisfy \eqref{eq:moment}. Put
$r=\rank K$ and $\rho=r/M$.

\begin{lemma}\label{lem:graph}
Suppose $G$ is $\lambda$-expanding with $\lambda<h+1$. Then
\begin{enumerate}
\item $\rho\ge1-2hN/M$;
\item $\covol(K)^{2/r}\le d^{\,3(1-\rho)/\rho}$;
\item every nonzero $x\in K$ has at least $\sigma m_G$ nonzero coordinates,
 where
 \begin{equation}\label{eq:sigma}
 \sigma=\frac{(h+1)(h+1-\lambda)}{d(d-\lambda)} .
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) There are $2Nh$ equations.

(2) The rows of \eqref{eq:moment}, restricted to $E'$, have rank $M-r$.
Each row has at most $d$ nonzero entries, each of absolute value less than
$P/2$. We may take $P<2d$ by Bertrand's postulate, so each row has squared
length at most $d^3$. Fact (3) of Section~\ref{sec:prelim} gives
$\covol(K)^2\le d^{3(M-r)}$, which is the claim.

(3) Fix a vertex $v$ and suppose that the values $x_e$ on the edges at $v$
are not all zero. Any $h$ columns of the $h\times d$ matrix
$([a_v(e)^j]_P)$ are linearly independent modulo $P$, since they form a
Vandermonde matrix with distinct nodes in $\F_P$. A nonzero integer
solution, divided by the greatest common divisor of its entries, is
nonzero modulo $P$; hence it has at least $h+1$ nonzero entries.

Call a vertex active if some edge at $v$ carries a nonzero value. Let
$S_1,S_2$ be the active vertices on the two sides, and put
$a=|S_1|/N$, $b=|S_2|/N$, $t=\sqrt{ab}$. Since $x\ne0$, both sets are
nonempty. Every edge with a nonzero value joins $S_1$ to $S_2$, and each
active vertex lies on at least $h+1$ such edges. Hence the number $Z$ of
nonzero coordinates of $x$ satisfies
\begin{equation}\label{eq:Z-lower}
 (h+1)N\max(a,b)\le Z\le e(S_1,S_2),
\end{equation}
where $e(S_1,S_2)$ is the number of edges between $S_1$ and $S_2$. Let $A$
be the $N\times N$ biadjacency matrix. Its largest singular value is $d$,
with both singular vectors equal to the all-ones vector $\mathbf 1$, and
its other singular values are at most $\lambda$. Write
$\mathbf 1_{S_1}=a\mathbf 1+f$ and $\mathbf 1_{S_2}=b\mathbf 1+g$ with
$f,g\perp\mathbf 1$. Then
\[
 e(S_1,S_2)=\mathbf 1_{S_1}^{\mathsf T}A\,\mathbf 1_{S_2}
 =dabN+f^{\mathsf T}Ag
 \le dabN+\lambda\norm f\norm g
 =dabN+\lambda N\sqrt{a(1-a)b(1-b)} .
\]
Since $\sqrt{(1-a)(1-b)}\le1-t$, we get $e(S_1,S_2)\le N(dt^2+\lambda t(1-t))$.
Combining with \eqref{eq:Z-lower} and $\max(a,b)\ge t$ gives
$h+1\le dt+\lambda(1-t)$, that is $t\ge(h+1-\lambda)/(d-\lambda)$. Then
\[
 Z\ge(h+1)Nt\ge\frac{(h+1)(h+1-\lambda)}{d-\lambda}\,N=\sigma m_G .\qedhere
\]
\end{proof}

\subsection{Putting a Leech vector on every edge}

Let $B$ be the Leech lattice of Section~\ref{sec:leech} and put
$A=B^{E'}=B^M$, with the orthogonal sum metric. The lattice
\[
 L=K\otimes_{\Z}B\subseteq A
\]
consists of the vectors $(x_e)_{e\in E'}$, $x_e\in B$, which satisfy the
moment equations \eqref{eq:moment} with vector values. Its rank is
$n=24r$, and since $\covol(B)=1$,
\begin{equation}\label{eq:L-covol}
 \covol(L)^{2/n}=\covol(K)^{2/r}\le d^{\,3(1-\rho)/\rho}.
\end{equation}
By \eqref{eq:leech}, each component satisfies $\sqrt8\,x_e\in\Z^{24}$, and
for each of the $24$ coordinates the integer vector
$(\sqrt8\,x_{e,i})_{e\in E'}$ lies in $K$. Applying
Lemma~\ref{lem:graph}(3) to a coordinate $i$ in which a nonzero $x\in L$
has a nonzero entry, we see that at least $\sigma m_G$
of the components $x_e$ are nonzero. Each has squared length at least $4$,
so
\begin{equation}\label{eq:L-min}
 \lambda_1(L)^2\ge4\sigma m_G .
\end{equation}
Finally, the moment equations have integer coefficients, so they commute
with any linear map applied to all components simultaneously. In
particular, if $\beta$ is an injective endomorphism of $B$ applied
componentwise, $y\in A$ and $\beta y\in L$, then $y\in L$.

If $G$ is replaced by a disjoint union of $C$ copies of the same graph, the
moment equations decouple, $K$ is the direct sum of the kernels of the
copies, and Lemma~\ref{lem:graph} and \eqref{eq:L-covol} hold unchanged,
with $N$ and $m_G$ referring to a single copy. Indeed a nonzero vector is
nonzero on at least one copy.

The lattice $L$ alone is a poor packing: its minimum is of order $m_G/d^2$
while its rank is of order $m_G$. The congruences of the next two
sections raise the minimum by a large fixed factor, and the graph kernel
is used only for vectors that are divisible by that factor.

\section{A simple construction: one Gaussian prime and two code flags}\label{sec:partI}

This section proves Theorem~\ref{thm:A}. The construction uses only the
complex structure $J$ of the Leech lattice, a single prime of the Gaussian
integers, and two nested families of algebraic-geometry codes. It is a
multilevel version of Construction~D \cite[Chapter~8]{splag} over
$\Z[i]$, intersected with the graph lattice of
Section~\ref{sec:graph}.

\subsection{Parameters}

Fix
\[
 Q=2^{36},\qquad d=Q+1,\qquad h=2^{20},\qquad \lambda=2^{19},
 \qquad\delta=\frac57 .
\]
For $u\ge2$ let $G_u$ be the bipartite double cover of Morgenstern's
Cayley graph on $\PSL_2(\F_{Q^{2u}})$ (Section~\ref{sec:ramanujan}). It is
$d$-regular and $\lambda$-expanding, with $N=Q^{6u}-Q^{2u}$ vertices on
each side and $m_G=dN$ edges. Let $E'$ consist of the first
\begin{equation}\label{eq:M-partI}
 M=4095\cdot2^{216u+24}=\tfrac{4095}{4096}\,Q^{6u+1}
\end{equation}
edges in a fixed ordering, and let $P$ be the least prime with $P\ge d$.
Then $m_G/M=\tfrac{4096}{4095}(1+Q^{-1})(1-Q^{-4u})>1$, and
Lemma~\ref{lem:graph}(1) gives
\begin{equation}\label{eq:rho-partI}
 \rho\ \ge\ 1-\frac{2hN}{M}\ >\ 1-\frac{2h}{Q}\cdot\frac{4096}{4095}
 =\rho_0:=\frac{32759}{32760}.
\end{equation}
Let $L=K\otimes B\subseteq A=B^M$ be the lattice of
Section~\ref{sec:graph}, of rank $n=24r$.

\subsection{The Gaussian structure and the code flags}

By \eqref{eq:quaternion-relations}, $J$ makes $B$ a module over the
Gaussian integers $\calO=\Z[i]$, with $i$ acting as $J$. It is torsion free,
hence free of rank $12$. Put $\varpi=1+i$. Then $\varpi$ acts as the
similarity $I+J$ of squared scale $2$, and $B/\varpi B\cong\F_2^{12}$. Fix an
$\calO$-basis of $B$ and write $\zeta(x)\in\calO^{12M}$ for the coordinates of
$x\in A$. Reducing modulo $\varpi$ identifies $A/\varpi A$ with
$(\F_2^{12})^M$. We identify $\F_2^{12}$ with $\F_{2^{12}}$, and pairs of
consecutive components, $(\F_2^{12})^2$, with $\F_{2^{24}}$.

For $0\le j<36$ put $d_j=\lceil\delta M/2^j\rceil$. We use two
Garcia--Stichtenoth towers (Section~\ref{sec:tower}):
\begin{itemize}
\item $s=64$ at height $k_1=36u+5$, so that $\F_{s^2}=\F_{2^{12}}$ and, by
 \eqref{eq:tower-count}, exactly $N_{64}(k_1)=M$ split places;
\item $s=4096$ at height $k_2=18u+2$, so that $\F_{s^2}=\F_{2^{24}}$ and
 $N_{4096}(k_2)=\tfrac{4097}{2048}\cdot\tfrac M2\ge\tfrac M2$.
\end{itemize}
Write $g_1,g_2$ for their genera. By \eqref{eq:tower-genus},
\begin{equation}\label{eq:genus-partI}
 g_1-1\le\frac M{63},\qquad g_2-1\le\frac{4097\,M}{4096\cdot4095}.
\end{equation}
For $0\le j<10$ let $C_j\subseteq\F_{2^{12}}^M$ be the one-point code
$\ev\,\mathcal L((M-d_j)P_\infty)$ on the $M$ split places of the first
tower. For $10\le j<36$ let $C_j\subseteq\F_{2^{24}}^{M/2}$ be the code
$\ev\,\mathcal L((M/2-d_j)P_\infty)$ on the first $M/2$ split places of the
second tower, read on pairs of consecutive components. Each $C_j$ is an
$\F_2$-subspace of $A/\varpi A$. A nonzero word of $C_j$ has at least $d_j$
nonzero symbols, and every nonzero symbol contains at least one nonzero
component of $B/\varpi B$. The codes increase with $j$ within each range,
and Section~\ref{sec:tower} bounds their $\F_2$-codimensions $r_j$ by
\begin{equation}\label{eq:rows-partI}
 r_j\le12(d_j+g_1-1)\ \ (j<10),\qquad
 r_j\le24(d_j+g_2-1)\ \ (10\le j<36).
\end{equation}

Choose parity checks compatibly with the nesting. For $j<10$ choose
$\F_2$-linear forms on $A/\varpi A$ whose common kernel is $C_j$, such that
the forms chosen for $C_{j+1}$ are a subset of those chosen for $C_j$; do
the same for $10\le j<36$. Lift every form, once and for all, to a
$\calO$-linear form on $\calO^{12M}$ with coefficients in $\{0,1\}$, and let
$H_j$ be the matrix of lifted forms at level $j$.

\subsection{The lattice and its minimum}

Define
\begin{equation}\label{eq:Lambda-partI}
 \Lambda_u=\bigl\{x\in L:\ H_j\,\zeta(x)\equiv0\pmod{\varpi^{\,j+1}}
 \ \text{for }0\le j<36\bigr\}.
\end{equation}
It is a subgroup of $L$ containing $\varpi^{36}L$, so it has rank $n$.

\begin{proposition}\label{prop:min-partI}
$\lambda_1(\Lambda_u)^2\ge4\delta M$.
\end{proposition}

\begin{proof}
Let $0\ne x\in\Lambda_u$ and let $j$ be the largest integer with
$x\in\varpi^jA$, capped at $36$.

Suppose $j<36$, and write $x=\varpi^jy$ with $y\in A\setminus\varpi A$. Then
$y\in L$ by the remark at the end of Section~\ref{sec:graph}. The
condition at level $j$ reads $\varpi^jH_j\zeta(y)\equiv0\pmod{\varpi^{j+1}}$,
so $H_j\zeta(y)\equiv0\pmod\varpi$, which says that the residue of $y$
modulo $\varpi A$ lies in $C_j$. This residue is nonzero, so $y$ has at least
$d_j$ nonzero components, each of squared length at least $4$. Since
$\varpi$ has squared scale $2$,
\[
 \norm x^2=2^j\norm y^2\ge2^j\cdot4d_j\ge4\delta M .
\]

Suppose $j=36$, and write $x=\varpi^{36}y$ with $0\ne y\in L$. Then
\eqref{eq:L-min} gives $\norm x^2=2^{36}\norm y^2\ge4Q\sigma m_G$. With the
parameters above one checks directly that $Q\sigma>1$, and $m_G>M$, so
$\norm x^2>4M>4\delta M$.
\end{proof}

\subsection{The index}

\begin{lemma}\label{lem:index-partI}
$\displaystyle\log_2[L:\Lambda_u]\le\sum_{j=0}^{9}r_j+11\,r_{10}+\sum_{j=11}^{35}r_j .$
\end{lemma}

\begin{proof}
Consider one lifted form $\ell$, and let $b$ be the last level at which it
is used. Since the forms are nested, $\ell$ is used at every level of its
range up to $b$, and the strongest condition it imposes is
$\ell(\zeta(x))\equiv0\pmod{\varpi^{b+1}}$. The other conditions on $\ell$
follow from this one. A single $\calO$-linear congruence modulo
$\varpi^{b+1}$ has index at most $|\calO/\varpi^{b+1}\calO|=2^{b+1}$ in any
lattice. Multiplying over the forms, and using fact (2) of
Section~\ref{sec:prelim}, the exponent of $2$ is
$\sum_\ell(b_\ell+1)$. If a range of levels $a_0\le j\le b_0$ uses
$r_{a_0}\ge r_{a_0+1}\ge\cdots$ forms, this sum equals
$(a_0+1)r_{a_0}+\sum_{a_0<j\le b_0}r_j$. Applying this with $a_0=0$ and
$a_0=10$ gives the lemma.
\end{proof}

\subsection{The coefficient}

Insert \eqref{eq:rows-partI}, \eqref{eq:genus-partI} and
$d_j\le\delta M2^{-j}+1$ into Lemma~\ref{lem:index-partI}. The result is
\begin{equation}\label{eq:index-partI}
 \log_2[L:\Lambda_u]\le12M\Bigl(\delta S+T+\frac{82}{M}\Bigr),
\end{equation}
where
\[
 S=\sum_{j=0}^{9}2^{-j}+\frac{22}{2^{10}}+2\sum_{j=11}^{35}2^{-j}
 =\frac{1035}{512}-2^{-34},\qquad
 T=\frac{10}{63}+\frac{36\cdot4097}{2048\cdot4095}.
\]
The factor $2$ in $S$ and the coefficient $24$ in \eqref{eq:rows-partI}
come from the pairs of components, and the term $22/2^{10}$ comes from the
factor $11$ at level $10$. The constant $82=10+2\cdot36$ accounts for the
rounding of the $d_j$.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By fact (1) of Section~\ref{sec:prelim}, \eqref{eq:L-covol} and
\eqref{eq:index-partI},
\[
 \log_2\covol(\Lambda_u)^{2/n}
 \le\frac{3(1-\rho)\log_2d+\delta S+T+82/M}{\rho}.
\]
Exact rational arithmetic gives $\tfrac57S+T+82/2^{16}<\tfrac{13}{8}$. Since
$M>2^{16}$, $d<2^{37}$ and $(1-\rho)/\rho<1/32759$,
\[
 \log_2\covol(\Lambda_u)^{2/n}<\frac{111}{32759}+\frac{13}{8}\cdot
 \frac{32760}{32759}=\frac{53346}{32759}<\frac{163}{100}.
\]
On the other hand Proposition~\ref{prop:min-partI} gives
$\lambda_1(\Lambda_u)^2/n\ge4\delta M/(24\rho M)\ge5/42$. Hence
\[
 \frac{\gamma(\Lambda_u)}{n}\ \ge\ \frac5{42}\,2^{-163/100}\ >\ \frac1{26},
\]
the last inequality being equivalent to $65^{100}>21^{100}\,2^{163}$.

For the limit, keep the exact budget. With $X=3\log d+(\delta S+T)\log 2$,
\[
 \frac{\gamma(\Lambda_u)}{n}\ \ge\ \frac{\delta d^3}{6}\cdot
 \frac{e^{-X/\rho}}{\rho}\cdot 2^{-82/(\rho M)}.
\]
The function $\rho\mapsto\rho^{-1}e^{-X/\rho}$ is increasing on $(0,1]$
because $X>1$, so we may replace $\rho$ by $\rho_0$. Letting $u\to\infty$,
\[
 \liminf_{u\to\infty}\frac{\gamma(\Lambda_u)}{n}\ \ge\
 \frac{\delta}{6\rho_0}\,d^{-3(1-\rho_0)/\rho_0}\,
 2^{-(\delta S+T)/\rho_0}=0.03863558809\ldots .
\]
Finally $n=24r\ge24\rho_0M\to\infty$.
\end{proof}

\subsection{Computing a basis}\label{sec:basis}

The lattice $\Lambda_u$ is defined by integer linear equations and
congruences, so a basis can be computed by integer linear algebra. Write
$z\in\Z^{24M}$ for the real and imaginary parts of $\zeta(x)$. Since
$\varpi^{36}=-2^{18}$, the condition at level $j$ is equivalent to
$\varpi^{35-j}H_j\zeta\equiv0\pmod{2^{18}}$, which is a system of integer
congruences modulo $2^{18}$ in $z$. Together with the moment equations,
$\Lambda_u$ corresponds to
\[
 \mathcal Z=\{z\in\Z^{24M}:\ Rz=0,\ Cz\equiv0\pmod{2^{18}}\}
\]
for explicit integer matrices $R$ and $C$. Let $K_0$ be a basis of the integer
kernel of $R$, and let $U(CK_0)V=\operatorname{diag}(s_1,\ldots)$ be a Smith
normal form with $U,V$ unimodular. Put $f_i=2^{18}/\gcd(2^{18},s_i)$, with
$f_i=1$ when $s_i=0$. Then the columns of $K_0V\operatorname{diag}(f_i)$ form
a basis of $\mathcal Z$. Indeed, every solution of $Rz=0$ is $z=K_0Vw$ for a
unique integer vector $w$, and the congruence becomes $s_iw_i\equiv0$ modulo
$2^{18}$ in each coordinate.

\begin{theorem}\label{thm:algorithm}
With the parameters above fixed, a basis of $\Lambda_u$ can be computed by a
deterministic algorithm in time polynomial in $n$.
\end{theorem}

\begin{proof}[Sketch]
The group $\PSL_2(\F_{Q^{2u}})$ has $O(n)$ elements, and $\log n=\Theta(u)$.
A defining polynomial of $\F_{Q^{2u}}$ over $\F_Q$ can be found
deterministically by testing the $O(Q^{2u})=O(n^{1/3})$ monic polynomials
of degree $2u$ in a fixed order, so the graph and the moment equations
are computed in polynomial time. The two towers have $O(n)$ rational places
of interest and genus $O(n)$, and the function fields at height $k$ have
presentations of size polynomial in $s^{k}=O(n)$. Bases of the
Riemann--Roch spaces can then be computed in polynomial time
\cite{hess}, \cite[Appendix~B]{eisentrager-hallgren}; factoring over the
fixed field $\F_{s^2}$ of characteristic two is deterministic polynomial
time by Berlekamp's algorithm. The Hermite and Smith normal forms are
computed in polynomial time by \cite{kannan-bachem}. A Euclidean basis is
obtained by multiplying by the fixed $24\times24$ matrix of the Leech basis.
\end{proof}

The parameter $u$ is logarithmic in $n$, and every constant above is fixed.
The ranks are astronomically large; the theorem is asymptotic.

\section{The stronger construction: several primes and multilevel flags}\label{sec:partII}

This section proves Theorem~\ref{thm:B}. Compared with
Section~\ref{sec:partI} there are three changes. First, congruences are
imposed at several primes, using similarities of the Leech lattice of
squared scale $2,3,5,7,11,13,23$ and $289$; a prime of larger norm buys more
squared length per level. Second, each prime carries its own multilevel
code flag. Third, the codes at different primes are made compatible by
transporting each of them through the similarities of the preceding
stages (Lemma~\ref{lem:transport}). The minimum is again read off from the
first nonzero digit of a vector, now in a mixed radix expansion.

\subsection{Two lemmas on congruence modules}

Let $\alpha$ be one of the similarities of Section~\ref{sec:leech}, either
$\alpha=aI+bJ+cK+dJK$ of prime squared scale $p$, or $\alpha=pI$. Put
$\calO=\Z[\alpha]$; in both cases $\calO$ is a domain with
$\calO/\alpha\calO\cong\F_p$. Let $A=B^M$, on which $\alpha$ acts
componentwise, and let $m=\dim_{\F_p}A/\alpha A$, which is $12M$ or $24M$.

\begin{lemma}[Multilevel construction over $\calO$]\label{lem:local}
Let $R\ge1$ and let $C_0\subseteq C_1\subseteq\cdots\subseteq C_{R-1}$ be
$\F_p$-subspaces of $A/\alpha A$. There is an $\calO$-submodule
$\Gamma\subseteq A$ with $\alpha^RA\subseteq\Gamma$ such that
\begin{equation}\label{eq:local}
 [A:\Gamma]=p^{\sum_{j<R}(m-\dim C_j)}
 \quad\text{and}\quad
 \{\,y\bmod\alpha A:\ y\in A,\ \alpha^jy\in\Gamma\,\}=C_j\quad(0\le j<R).
\end{equation}
\end{lemma}

\begin{proof}
Choose an $\F_p$-basis $\bar e_1,\ldots,\bar e_m$ of $A/\alpha A$ adapted to
the flag, and let $a_i$ be the least $j$ with $\bar e_i\in C_j$, or $a_i=R$
if there is none. Choose lifts $e_i\in A$ and put
\[
 \Gamma=\alpha^RA+\sum_{i=1}^m\calO\,\alpha^{a_i}e_i .
\]
The map $\phi:(\calO/\alpha^R\calO)^m\to A/\alpha^RA$,
$(c_i)\mapsto\sum c_ie_i$, is surjective: reduce an element modulo $\alpha$,
subtract the corresponding combination of the $e_i$, divide by $\alpha$, and
repeat. Both sides have $p^{Rm}$ elements, since $|\calO/\alpha\calO|=p$ and
$[A:\alpha A]=p^m$, so $\phi$ is an isomorphism. It maps
$\bigoplus_i\alpha^{a_i}\calO/\alpha^R\calO$ onto $\Gamma/\alpha^RA$, so
$[A:\Gamma]=p^{\sum_ia_i}$. Since $\#\{i:a_i>j\}=m-\dim C_j$, this is the
first claim. For the second, write $y\equiv\sum c_ie_i$ modulo $\alpha^RA$.
Then $\alpha^jy\in\Gamma$ if and only if
$\alpha^jc_i\in\alpha^{a_i}\calO+\alpha^R\calO$ for all $i$. For $a_i\le j$
this always holds. For $a_i>j$ it holds if and only if
$c_i\in\alpha^{a_i-j}\calO+\alpha^{R-j}\calO$, because $\calO$ is a domain,
and in particular it forces $c_i\in\alpha\calO$. Hence the residue of $y$
lies in the span of the $\bar e_i$ with $a_i\le j$, which is $C_j$.
Conversely every element of $C_j$ is the residue of some
$y=\sum_{a_i\le j}c_ie_i$, and for such $y$ we have $\alpha^jy\in\Gamma$.
\end{proof}

The module $\Gamma$ is the multilevel Construction~D of the flag over
the ring $\calO$; compare \cite[Chapter~8, Section~8]{splag} for the case
$\calO=\Z$.

\begin{lemma}[Transport]\label{lem:transport}
Let $\Gamma\subseteq A$ be a subgroup with $p^eA\subseteq\Gamma$, and let
$\beta$ be an endomorphism of $A$ whose determinant is prime to $p$. Put
$\widehat\Gamma=\beta\Gamma+p^eA$. Then $[A:\widehat\Gamma]=[A:\Gamma]$,
and for $y\in A$ we have $\beta y\in\widehat\Gamma$ if and only if
$y\in\Gamma$.
\end{lemma}

\begin{proof}
The map $\beta$ induces an automorphism of $A/p^eA$, and
$\widehat\Gamma/p^eA$ is the image of $\Gamma/p^eA$. This gives the index.
If $\beta y=\beta\gamma+p^ez$ with $\gamma\in\Gamma$, then $\beta(y-\gamma)\in
p^eA$, so $y-\gamma\in p^eA\subseteq\Gamma$. The converse is clear.
\end{proof}

\subsection{The stages}

The construction uses the following eight similarities, in this order.
In the table, $q_s$ is the squared scale of $\alpha_s$, $p_s$ the prime
with $q_s$ a power of $p_s$, $R_s$ the number of levels at that stage,
$l_s=\dim_{\F_{p_s}}B/\alpha_sB$, and $D_s=\prod_{i<s}q_i^{R_i}$.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}clrrrrr@{}}
\toprule
$s$ & $\alpha_s$ & $p_s$ & $q_s$ & $R_s$ & $l_s$ & $D_s$\\
\midrule
1 & $J+K$ & 2 & 2 & 4 & 12 & 1\\
2 & $I+J+K$ & 3 & 3 & 2 & 12 & 16\\
3 & $2I+J$ & 5 & 5 & 2 & 12 & 144\\
4 & $2I+J+K+JK$ & 7 & 7 & 1 & 12 & 3600\\
5 & $3I+J+K$ & 11 & 11 & 1 & 12 & 25200\\
6 & $3I+2J$ & 13 & 13 & 1 & 12 & 277200\\
7 & $3I+3J+2K+JK$ & 23 & 23 & 1 & 12 & 3603600\\
8 & $17I$ & 17 & 289 & 85 & 24 & 82882800\\
\bottomrule
\end{tabular}
\end{center}
By \eqref{eq:similarity} each $\alpha_s$ is a similarity of squared scale
$q_s$ mapping $B$ into $B$. The eight primes $p_s$ are distinct. In every
row $p_s^{l_s}=q_s^{12}$, and we identify $B/\alpha_sB$ additively with
$\F_{q_s^{12}}$. Put
\[
 \beta_s=\alpha_1^{R_1}\alpha_2^{R_2}\cdots\alpha_{s-1}^{R_{s-1}},
 \qquad
 \beta_{\rm end}=\beta_9,\qquad
 D=\prod_{s=1}^8q_s^{R_s}=82882800\cdot289^{85}.
\]
So $\beta_s$ is a similarity of squared scale $D_s$, and $\det\beta_s$ is a
power of $D_s$, hence prime to $p_s$. The similarities do not commute in
general, which is why the order matters and why transport is needed.

\subsection{Graph and code lengths}

Fix
\[
 \begin{gathered}
 Q=2^{120},\quad d=Q+1,\quad h=2^{62},\quad\lambda=2^{61},\\
 \kappa=\frac{4095}{4096},\quad C=\Bigl\lfloor\frac{\kappa Q^6}{d}\Bigr\rfloor,
 \quad\tau=\frac{Cd}{Q^6},\quad\delta=\frac{711612}{10^6}.
 \end{gathered}
\]
For each odd squared scale $q\in\{3,5,7,11,13,23,289\}$ put
$\theta_q=\log Q/\log q$, which is irrational. For an integer $t\ge2^{20}$
let $v=v(t)$ be the least integer $v\ge t$ such that
$\norm{v\theta_q}_{\R/\Z}<1/t$ for all seven values of $q$. It exists by
Dirichlet's simultaneous approximation theorem, and it can be found by
integer comparisons: for $m_q$ the integer nearest to $v\theta_q$, the
condition reads $q^{tm_q-1}<Q^{vt}<q^{tm_q+1}$. Put $m_2=120v$, so that
$2^{m_2}=Q^v$.

Let $G$ be the disjoint union of $C$ copies of the bipartite double cover
of Morgenstern's Cayley graph on $\PSL_2(\F_{Q^{2(v-1)}})$
(Section~\ref{sec:ramanujan}). A single copy is $d$-regular and
$\lambda$-expanding, with $N=Q^{6(v-1)}-Q^{2(v-1)}$ vertices on each side and
$m_G=dN$ edges. Use all $M=Cm_G$ edges. With $X=Q^{6v}$ this gives
\begin{equation}\label{eq:M-partII}
 M=\tau X\bigl(1-Q^{-4(v-1)}\bigr)<\kappa X,
\end{equation}
and Lemma~\ref{lem:graph}(1) gives $\rho\ge\rho_0:=1-2h/d$. Let $P$ be the
least prime $\ge d$ and let $L\subseteq A=B^M$ be the lattice of
Section~\ref{sec:graph}, of rank $n=24r$.

For each squared scale $q$ in the table use the Garcia--Stichtenoth tower
over $\F_{s^2}$ with $s=q^6$, at height $m_q-1$. By
\eqref{eq:tower-count} it has
\[
 N_q=(1-q^{-12})\,q^{6m_q}
\]
split places. For $q=2$ this is $\kappa X$. For odd $q$, the choice of $v$
gives $q^{6m_q}\ge Xq^{-6/t}$, and since $6\log q<42$,
$N_q/X\ge(1-3^{-12})(1-42/t)>\kappa$. So in all cases $N_q>M$ by
\eqref{eq:M-partII}. By \eqref{eq:tower-genus} and \eqref{eq:M-partII}, the
genus $g_q$ satisfies
\begin{equation}\label{eq:eta}
 \limsup_{t\to\infty}\frac{g_q-1}{M}\le\eta_q:=\frac{1-q^{-12}}{\tau\,(q^6-1)} .
\end{equation}

\subsection{The lattice}

At stage $s$ and level $0\le j<R_s$ put
\[
 d_{s,j}=\Bigl\lceil\frac{\delta M}{D_sq_s^{\,j}}\Bigr\rceil,
 \qquad
 C_{s,j}=\ev\,\mathcal L\bigl((M-d_{s,j})P_\infty\bigr)
 \subseteq\F_{q_s^{12}}^{M},
\]
evaluated at the first $M$ split places of the tower for $q_s$. These codes
increase with $j$, have minimum distance at least $d_{s,j}$, and have
$\F_{p_s}$-codimension at most $l_s(d_{s,j}+g_{q_s}-1)$ in $A/\alpha_sA$.
Let $\Gamma_s$ be the module given by Lemma~\ref{lem:local} for
$\alpha=\alpha_s$, $R=R_s$ and the flag $(C_{s,j})_{j<R_s}$, and put
\[
 \widehat\Gamma_s=\beta_s\Gamma_s+p_s^{R_s}A,\qquad
 \Lambda_t=L\cap\bigcap_{s=1}^{8}\widehat\Gamma_s .
\]
Lemma~\ref{lem:transport} applies with $e=R_s$, since
$p_s^{R_s}A=\alpha_s^{R_s}(\alpha_s^*)^{R_s}A\subseteq\alpha_s^{R_s}A
\subseteq\Gamma_s$ (for the last stage $\alpha_s^*=1$ in this formula).

The lattice $\Lambda_t$ has rank $n$. Indeed $\beta_{\rm end}$ maps $L$ into
$L$, and for each $s$ it maps $A$ into
$\beta_s\alpha_s^{R_s}A\subseteq\beta_s\Gamma_s$.

\subsection{The minimum}

\begin{proposition}\label{prop:min-partII}
$\lambda_1(\Lambda_t)^2\ge4\delta M$.
\end{proposition}

\begin{proof}
Let $0\ne x\in\Lambda_t$. Let $s$ be the least index such that
$x\notin\beta_{s+1}A$, or $s=9$ if $x\in\beta_9A=\beta_{\rm end}A$.

Suppose $s\le8$. Then $x=\beta_sw$ with $w\in A\setminus\alpha_s^{R_s}A$.
Let $j<R_s$ be maximal with $w\in\alpha_s^jA$ and write $w=\alpha_s^jy$, so
that $y\notin\alpha_sA$. Since $x\in\widehat\Gamma_s$,
Lemma~\ref{lem:transport} gives $\alpha_s^jy\in\Gamma_s$, and
Lemma~\ref{lem:local} puts the nonzero residue of $y$ modulo $\alpha_sA$ in
$C_{s,j}$. So at least $d_{s,j}$ components of $y$ are nonzero, and
\[
 \norm x^2=D_sq_s^{\,j}\norm y^2\ge4D_sq_s^{\,j}d_{s,j}\ge4\delta M .
\]

Suppose $s=9$, so $x=\beta_{\rm end}y$ with $0\ne y\in A$. Since
$\beta_{\rm end}$ acts componentwise and is injective, $y\in L$. By
\eqref{eq:L-min}, $\norm x^2=D\norm y^2\ge4D\sigma m_G$. The fixed integers
satisfy $D\sigma>\delta C$ (in fact $D\sigma/(\delta C)>25$), so
$\norm x^2>4\delta Cm_G=4\delta M$.
\end{proof}

The last case is the only place where the graph enters. With $84$ levels
at the last stage instead of $85$, the inequality $D\sigma>\delta C$ fails.

\subsection{The index and the coefficient}

By fact (2) of Section~\ref{sec:prelim}, Lemma~\ref{lem:transport} and
Lemma~\ref{lem:local},
\begin{equation}\label{eq:index-partII}
 [L:\Lambda_t]\le\prod_{s=1}^8[A:\Gamma_s]
 \le\prod_{s=1}^8 q_s^{\,12\sum_{j<R_s}(d_{s,j}+g_{q_s}-1)} .
\end{equation}
Define
\[
 A_0=\sum_{s=1}^8\frac{\log q_s}{D_s}\sum_{j=0}^{R_s-1}q_s^{-j},
 \qquad
 B_0=\sum_{s=1}^8R_s\,\eta_{q_s}\log q_s .
\]

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Since $n=24\rho M$, Proposition~\ref{prop:min-partII} gives
$\lambda_1(\Lambda_t)^2/n\ge\delta/(6\rho)$. By \eqref{eq:L-covol},
\eqref{eq:index-partII} and \eqref{eq:eta}, and since the rounding in
$d_{s,j}$ costs a bounded number of symbols,
\[
 \log\covol(\Lambda_t)^{2/n}
 \le\frac{3(1-\rho)\log d+\delta A_0+B_0+o(1)}{\rho}
 \qquad(t\to\infty).
\]
As in the proof of Theorem~\ref{thm:A}, the function
$\rho\mapsto\rho^{-1}e^{-X/\rho}$ with $X=3\log d+\delta A_0+B_0>1$ is
increasing, so we may replace $\rho$ by $\rho_0$. Hence
\begin{equation}\label{eq:cB}
 \liminf_{t\to\infty}\frac{\gamma(\Lambda_t)}{n}\ \ge\
 c_B:=\frac{\delta}{6}\exp\Bigl(-\frac{\delta A_0+B_0+3(1-\rho_0)\log d}{\rho_0}\Bigr).
\end{equation}
Here $A_0=1.40525984714916\ldots$ and $B_0=0.04725276406630\ldots$, and
interval arithmetic with rational endpoints gives
$0.041617502643793227\le c_B\le0.041617502643793228$. The density bound
follows from \eqref{eq:exponent}: $E(c_B)=1.2462373\ldots$.
\end{proof}

\subsection{Remarks on the choices}

The coefficient \eqref{eq:cB} is explicit in the stage table, and the table
was chosen by comparing this formula across tables; no lattice was examined.
A level of squared scale $q$ placed after squared scale $U$ adds
$\log q\,(\delta/U+\eta_q)$ to the exponent in \eqref{eq:cB}. The first term
pays for the designed distance and the second for the genus of the tower.
Early levels need a large distance, so cheap squared scales $2$ and $3$ are
used there; after the squared scale has grown, the distance term is small
and the genus term dominates, which favours primes with small $\eta_q$, that
is, large residue fields. The final stage at $17$ has negligible cost and
exists only to make the graph case of Proposition~\ref{prop:min-partII}
work.

The basis algorithm of Section~\ref{sec:basis} applies with the obvious
changes: the congruences at stage $s$ become integer congruences modulo
$p_s^{R_s}$ after writing $\beta_s$ and the lifts in integer coordinates,
and the eight moduli are combined by the Chinese remainder theorem. The
choice of $v(t)$ costs time polynomial in $t=O(\log n)$.

\section{Limits of the method and a route beyond them}\label{sec:limits}

\subsection{A ceiling for counting nonzero components}

The minimum bounds of Propositions~\ref{prop:min-partI}
and~\ref{prop:min-partII} use one piece of information about a vector: at
its first nonzero digit, the code forces many nonzero components, and each
is charged the minimum $4$ of the Leech lattice. The next proposition shows
that no choice of primes, depths and distances can push this argument far
beyond Theorem~\ref{thm:B}.

Consider the construction of Section~\ref{sec:partII} with an arbitrary
finite sequence of levels, the $i$-th level having integer squared scale
$q_i\ge2$, and write $U_i=q_1\cdots q_{i-1}$ and $D=q_1\cdots q_k$. The
certified coefficient then has the form \eqref{eq:cB}, with
$A_0=\sum_i\log q_i/U_i$ and some $B_0\ge0$.

\begin{proposition}\label{prop:ceiling}
For every such sequence, $A_0\ge2\log2\,(1-1/D)$. Consequently the
right-hand side of \eqref{eq:cB} is at most
\[
 \frac{1}{12e\log2\,(1-1/D)}\qquad\text{and}\qquad
 \frac1{12e\log2}=0.0442281\ldots
\]
is an upper bound for every certificate of this kind in which $D$ is large.
\end{proposition}

\begin{proof}
The function $f(q)=\log q-2\log2\,(1-1/q)$ vanishes at $q=2$ and has
derivative $(q-2\log2)/q^2>0$ for $q\ge2$, so
$\log q_i\ge2\log 2\,(1-1/q_i)$. Hence
\[
 A_0=\sum_i\frac{\log q_i}{U_i}\ge2\log2\sum_i\Bigl(\frac1{U_i}-\frac1{U_{i+1}}\Bigr)
 =2\log2\Bigl(1-\frac1D\Bigr).
\]
Since $B_0\ge0$ and $\rho_0\le1$, the right-hand side of \eqref{eq:cB} is at
most $(\delta/6)e^{-\delta A_0}\le1/(6eA_0)$.
\end{proof}

In the graph construction, $D$ must exceed $\delta C/\sigma$, which is
enormous, so the ceiling applies. Theorem~\ref{thm:B} reaches $94.1\%$ of it.
The remaining gap consists of the genus term $B_0$, which the
Drinfeld--Vl\u{a}du\c{t} bound \cite{drinfeld-vladut} prevents from being much smaller at squared
scale $2$, and the steps of squared scale larger than $2$.

\subsection{Two-digit weights in the Leech lattice}

To go further, a proof must charge some nonzero components more than $4$.
The Leech lattice offers room for this, as the following exact count shows.
Let $H=J+K$, so that $H^2=-2I$ and $HB\supseteq2B$.

\begin{proposition}\label{prop:fibres}
\begin{enumerate}
\item Every nonzero class of $B/HB$ contains exactly $48$ vectors of
 squared length $4$, and no shorter vectors.
\item The minimal squared lengths of the classes of $B/2B$ are distributed
 as follows: $0$ once, $4$ for $98280$ classes, $6$ for $8386560$ classes and
 $8$ for $8292375$ classes.
\item Fix a nonzero class $a\in B/HB$. Of the $4096$ classes of $B/2B$ lying
 over $a$, exactly $24$ have minimal squared length $4$, exactly $2048$ have
 $6$, and exactly $2024$ have $8$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\lambda_1(HB)^2=8$, two distinct vectors of squared length $4$
in the same class of $B/HB$ differ by a vector of squared length at least
$8$, so their inner product is at most $0$. A family of nonzero vectors with
pairwise nonpositive inner products in $\R^{24}$ has at most $48$ members.
No such vector lies in $HB$, and $196560=48(2^{12}-1)$ by
\eqref{eq:leech-theta}, so each of the $4095$ nonzero classes contains
exactly $48$ of them.

(2) If $x\equiv y\pmod{2B}$ and $x\ne\pm y$, then $(x\pm y)/2$ are nonzero
vectors of $B$, and
$\norm{(x+y)/2}^2+\norm{(x-y)/2}^2=(\norm x^2+\norm y^2)/2\ge8$. Hence a
class containing a vector of squared length $4$ or $6$ contains exactly one
opposite pair of vectors of squared length at most $7$, and no vector of
squared length $8$ shares a class with one of length $4$ or $6$. By
\eqref{eq:leech-theta} this gives $98280$ and $8386560$ classes of minimal
length $4$ and $6$. Two vectors of squared length $8$ in one class differ by
an element of $2B$, of squared length at least $16$, so their inner product
is at most $0$, and a class contains at most $48$ of them. There are
$2^{24}-1-98280-8386560=8292375$ remaining nonzero classes and
$398034000=48\cdot8292375$ vectors of squared length $8$, so each remaining
class contains exactly $48$, and none shorter.

(3) Because $B$ is even and unimodular, $\mathsf q(x)=\norm x^2/2\bmod2$ is a
nondegenerate quadratic form on $B/2B$ with polar form
$\langle x,y\rangle\bmod2$. The subspace $HB/2B$ has dimension $12$, and
$\mathsf q(Hy)=\norm y^2\equiv0$, so it is a maximal totally singular
subspace and equals its own orthogonal. On the coset $a+HB/2B$ with
$a\notin HB$, $\mathsf q(a+w)=\mathsf q(a)+\langle a,w\rangle$, and
$w\mapsto\langle a,w\rangle$ is a nonzero linear form; so $\mathsf q$ takes
the value $1$ exactly $2048$ times. Classes of minimal length $6$ have
$\mathsf q=1$, and classes of minimal length $4$ or $8$ have $\mathsf q=0$.
By (1) and (2), the $48$ vectors of length $4$ over $a$ give exactly $24$
classes modulo $2B$. The remaining $2024$ classes have minimal length $8$.
\end{proof}

Thus a single digit at squared scale $2$ always costs exactly $4$ per nonzero
component, but two consecutive digits cost at least $6$ per nonzero
component unless the second digit falls in one of $24$ out of $4096$
prescribed classes.

\subsection{A route beyond the Minkowski--Hlawka bound}\label{sec:route}

Suppose that a minimum argument for the same kind of lattice could charge
every nonzero component at the first nonzero digit an average of $4\varkappa$
instead of $4$. The designed distances could then be divided by
$\varkappa$, the distance term $\delta A_0$ in \eqref{eq:cB} would become
$\delta A_0/\varkappa$, and the proof of Proposition~\ref{prop:ceiling} would
give the ceiling $\varkappa/(12e\log2)$. This exceeds $1/(2\pi e)$ exactly when
\[
 \varkappa>\varkappa^{*}=\frac{6\log2}{\pi}=1.3238\ldots .
\]
Proposition~\ref{prop:fibres} shows that the local room exists: at the
binary stage, a second digit that avoids the $24$ cheap classes over every
nonzero first digit gives $\varkappa=3/2$. What is missing is a global
statement, a weighted distance bound for explicit pairs of nested codes in
which the second code is coupled to the first by a fixed linear map. Such a
statement would yield an explicit sequence of lattices with
$\gamma(\Lambda_n)\ge(c-o(1))n$ for some $c>1/(2\pi e)$, that is, with density
exponentially larger than $2^{-n}$ by \eqref{eq:exponent}.

We stress two points. First, nothing in this section is proved beyond
Propositions~\ref{prop:ceiling} and~\ref{prop:fibres}; the coefficients
proved in this paper are $66\%$ and $71\%$ of $1/(2\pi e)$. Second, the
required property cannot come from averaging. A first-moment count of the
vectors of $B^M$ shows that a sublattice of $B^M$ of given index whose short
vectors are distributed like those of a random coset has coefficient at most
$1/(2\pi e)$; this is the Minkowski--Hlawka bound in another guise. Exceeding
it requires codes and couplings whose algebraic structure prevents short
vectors more efficiently than chance does, in the way that the Leech lattice
itself does in dimension $24$. The constructions of this paper isolate that
requirement as a problem about weighted distances of explicit
algebraic-geometry codes.

\section{Verification of the finite computations}\label{sec:verification}

The proofs use a small number of finite identities, which can be checked by
hand with some patience and which we have checked by computer with exact
arithmetic.
\begin{enumerate}
\item The matrices $J$ and $K$ of \eqref{eq:JK} map a basis of the Leech
 lattice \eqref{eq:leech} into the lattice and satisfy
 \eqref{eq:quaternion-relations}; each of the eight similarities of
 Section~\ref{sec:partII} satisfies \eqref{eq:similarity} with the stated
 $q$ and has determinant $q^{12}$.
\item The inequality $Q\sigma>1$ of Section~\ref{sec:partI}, the bound
 $\tfrac57S+T+82/2^{16}<\tfrac{13}8$, and $65^{100}>21^{100}2^{163}$.
\item The inequality $D\sigma>\delta C$ of Section~\ref{sec:partII} and its
 failure with $84$ levels at the last stage, and rational enclosures of
 $A_0$, $B_0$ and $c_B$.
\item The arithmetic in the proof of Proposition~\ref{prop:fibres}.
\end{enumerate}
No step of the construction or of the proofs involves computing a lattice
minimum or selecting a lattice by its minimum.

\end{document}